\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{booktabs}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\soft}{\widetilde O}

\newcommand{\para}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\ep}[1]{\href{https://eprint.iacr.org/#1}{Cryptology ePrint Archive, #1}}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\numberwithin{equation}{section}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}

\hypersetup{pdftitle={Depth-Succinct Distributed Garbling for Arbitrary Boolean Circuits},pdfauthor={Guy Zyskind}}
\title{\bfseries\fontsize{17}{20}\selectfont Depth-Succinct Distributed Garbling\\[2pt]for Arbitrary Boolean Circuits}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begin{abstract}
Can mutually distrustful parties prepare and open a garbling using communication proportional to circuit depth and the number of external bits, even when wires skip arbitrary levels?
For a public Boolean circuit with $G$ binary gates, depth $D$ and $M$ external bits, we give a constant-round protocol in which each of $n$ garblers sends at most $(D+M+1)\operatorname{poly}(\lambda,n)$ bits, including one opening.
The bit complexity of each garbler and of the evaluator is at most $\widetilde O(G\lambda)+(D+M+1)\operatorname{poly}(\lambda,n)$.
The construction tolerates static malicious corruption of all but one garbler and possibly the evaluator, with selective abort. It uses small-secret Ring-LWE at a specified modulus, pseudorandom generators, private authenticated channels, broadcast and oblivious transfer.

All work proportional to the gate count on the garbler side precedes input selection. After release a single evaluator computes locally and returns one token per output for its owner to verify.
We authenticate the public computation on ciphertexts and garble only short private decoders by ordinary means. A public matrix per layer suffices to compute the secret corrections. A packed evaluator routes each wire occurrence through one separating interval and bounds the size and depth of the entire Boolean computation being authenticated.
\end{abstract}
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author asked OpenAI's Codex to identify open problems in secure computation. He chose to revisit distributed garbling, a question from his earlier project on multiparty computation, and asked for a construction that would extend the earlier investigation to general circuits. He directed the work through review and publication.

Codex proposed combining authentication of a public ciphertext computation with short private decoders. It developed the layer matrices, routing argument and proofs, wrote the manuscript and produced the Lean and Python checks. Separate Codex agents reviewed the security argument and the packed construction. The appendix describes the scope of formal verification.
\clearpage
\pagenumbering{arabic}
\section{Introduction}

Suppose a committee prepares a computation for clients who will choose their
inputs later. The committee should be able to leave once it has delivered the
garbling and one encoding of those inputs. One evaluator should then finish
the computation, even if every other party is offline. Each output owner
should be able to check its answer without trusting that evaluator. How
much must each committee member send, including the cost of revealing
the garbling?

Write $G$ for the number of fan-in-two gates, including XOR, $D$ for the
depth and $I,O$ for the numbers of input and output bits. Let $M=I+O$.
Li, Lin and Lu~\cite{LLL} give a protocol with sublinear sharing cost on
wide circuits, followed by a leading $(1+o(1))G$ bits per garbler to
reveal the core. Lu, Cao, Wang and Ren~\cite[Theorem~1]{LCWR} reduce the
leading communication for one evaluation to $(1/4+o(1))G$ on general
circuits and $O(G/\log\log\lambda)$ when all gate edges cross one level.
These bounds include an additional polynomial cost per level and external
port. The assumptions differ. Both prior constructions use locally
computable generators and their own Ring-LWE parameters. Here an
ordinary polynomial-stretch generator suffices and we specify our
Ring-LWE family in Section~\ref{sec:model}.

We use a representation in which the evaluator computes a public
Boolean circuit on ciphertexts. There is no need to send a masked truth
table for each retained gate.

\begin{theorem}\label{thm:main}
Let $C$ be a public Boolean circuit with unrestricted fan-out and arbitrary
forward wires. Let its dimensions and the number $n\ge2$ of garblers be
polynomially bounded in the security parameter $\lambda$.
Under the assumptions in Section~\ref{sec:model}, there is a constant-round
protocol for one evaluation with selective abort, secure against a static
malicious coalition of at most $n-1$ garblers and possibly the evaluator.
For a fixed polynomial $P$, put $A=(D+M+1)P(\lambda,n)$. Each garbler
sends at most $A$ bits for preparation and release together. Each garbler
and the evaluator use at most
\[
             \soft(G\lambda)+A
\]
bit operations, enlarging $P$ if necessary. All garbler work except
$A$ bit operations can take place before selection. Once delivery is
complete, the evaluator works alone and returns one $\lambda$-bit token
per output. Each owner verifies and decodes locally.
\end{theorem}

The communication is $o(G)$ when $A=o(G)$. For example, with a fixed
number of garblers, $G=\lambda^k$ and $D+M=O(\lambda^a)$, it suffices
that $k$ exceed $a$ plus the degree of the relevant polynomial in
$\lambda$. The result is asymptotic. The polylogarithms and the
polynomial overheads can be large. It provides no concrete crossover
with symmetric garbling. Throughout, $\soft$ suppresses fixed powers of
$\log(\lambda+G+D+I+O+2)$. Polynomial bounds multiplying depth or ports
absorb these logarithms on polynomial-size families.

\para{Why the timing matters}
For the input-output task alone the garblers could all evaluate encrypted
inputs and use a short malicious computation to check their results agree
and decrypt them. This keeps the committee online through the long
computation~\cite[Section~1.2]{LLL}. Alternatively, one could use secure
computation offline to run a central garbler that already produces short
outputs. To obtain the theorem that way one must also bound the encrypted
computation of the central garbler, its randomness, its input and output
keys and the cost of opening the result. Our construction uses secure
computation only for short records. The long garbler computation is
public and independent of all secret records.

\para{Ingredients and contribution}
Ishai, Li and Lin~\cite{ILL,Unified} discuss the use of public homomorphic
evaluation followed by private decryption in succinct garbling.
Li, Lin and Lu~\cite[Theorem~5.2]{Low} give a depth-succinct central
privacy-free garbling. Their distributed construction~\cite{LLL} develops
the use of linear garbler computations. In particular, Lu et
al.~\cite[Sections~3 and~4.3]{LCWR} give the product and read operations
we use below and express the garbler computation before rounding as a
public linear map. The distinction here is which map the parties
actually need to evaluate. In our representation it has just a short
list of outputs per layer. They can agree on the matrix and carry out
every rounding on the centralized value inside a short computation.
The structural charge per retained gate in~\cite{LCWR} concerns a different
release format.

Two other details are essential. Authenticated output bits of the public
computation must determine the input labels for private decryption without
giving away the alternate labels. We give a direct interface for this
step and a joint simulation for the delivered data. Also, the gate count
being charged for authentication is the size of the \emph{Boolean circuit
for encrypted evaluation}. We refine the packed evaluation analysis of
Gentry, Halevi and Smart~\cite{GHS} to account jointly for skipped levels,
public evaluation keys, depth and Boolean size. These bounds give the
local work in Theorem~\ref{thm:main}.

\section{Model and reduction}\label{sec:model}

\para{Execution}
The circuit, its wiring, a deterministic compiler, the owners of its
ports and a fresh session identifier are common input. Sending a new
circuit description is outside the bound. For definiteness take the owners
to be parties among the $n$ garblers. A garbler may also evaluate, or
the evaluator may be an additional recipient. A corrupted party is
corrupted in every role it holds. We count broadcast once for each
recipient and charge the evaluator separately if it is external. A
garbler acting as evaluator pays both costs.

The one-use functionality follows~\cite[Section~1]{LCWR}. Each owner
provides one bit per input port. A missing input or early global abort
terminates the execution with failure. Otherwise the functionality gives
the adversary the corrupted output bits, then permits it to suppress any
subset of the honest output ports. Each other honest port gets its true
bit. Only client outputs are external. We require computational real/ideal
indistinguishability with negligible correctness error. There is no
fairness guarantee. Preparation may precede the input choice. Its public
data and corrupted local shares can influence that choice. No one receives
a reconstructed core before selection, and a session cannot be activated
twice. Honest garblers keep their preparation records private and
separate from the application choosing their inputs.

\para{Assumptions}
Let $N$ be the least power of two at least $\lambda$, let
$u=\ceil{\log_2(\lambda+2)}$, $L=u^4$ and $q=2^L$. Write
$R=\mathbb Z[X]/(X^N+1)$ and $R_a=R/aR$. Assume decisional Ring-LWE
directly for this family. For a common small secret $s$ and independent
small errors $e_i$, polynomially many pairs
$(a_i,a_i s+e_i)$ with independent uniform $a_i\in R_q$ are
computationally indistinguishable from independent uniform pairs.
Use efficiently samplable secret and error distributions with coefficient
bound $B=\lambda^{O(1)}$, or truncate with negligible loss. All invocations
requiring independent secrets use fresh samples. A polynomial-stretch
pseudorandom generator (PRG) suffices for short private garblings.
We assume private authenticated channels, synchronous broadcast and
oblivious transfer (OT). We use the constant-round computationally
UC-secure OT-hybrid protocol of Ishai, Prabhakaran and
Sahai~\cite[Theorem~3]{IPS} for parallel bounded calls. Its cost on
circuits of size $\poly(\lambda,n)$ is absorbed in $P$.

\para{Public computation on encrypted packets}
We isolate the interface used by the construction. A deterministic
public Boolean circuit $P_C$ with $T$ gates and depth $h$ evaluates $C$
on encrypted inputs. All variable evaluation data are included in the
inputs to $P_C$. The initial data occupy $J$ packets of $\poly(\lambda)$
bits each, with prescribed public positions. A fixed packet has one
value. For each client bit one packet has two possible values, only the
selected one being delivered. We require the following properties.
\begin{enumerate}
\item For any prescribed selection, the selected ciphertexts together
with all fixed evaluation data are indistinguishable from the analogous
view with zero inputs. The selector may retain auxiliary information
chosen together with the inputs independently of the packet sampler's
coins. Only one selection is exposed.
\item Each answer is recovered from the corresponding public result bits
and a secret key by a fixed $\poly(\lambda)$-size circuit. The probability
of any decryption error is negligible.
\item Independent key records, both options at a selectable port and all
fixed packets can be generated by $O(J+I+O+1)$ bounded calls in a
constant number of batches. Each uses a bounded number of short records.
All packet generation randomness is independent of the authentication
randomness below.
\end{enumerate}
Include a packet for the constant one. A port may use a ciphertext also
used at other output ports. In Section~\ref{sec:packed} we establish
this interface with
\begin{equation}\label{eq:trace}
 T=\soft\bigl(G+\lambda(D+M+1)\bigr),\qquad
 h=\soft(D+1),\qquad J=\soft(D+M+1).
\end{equation}

\begin{proposition}\label{prop:lift}
Given this interface, let $S=1+h+J+I+O$. One use costs at most
$S\poly(\lambda,n)$ bits per garbler, including release, with
$\soft(T\lambda)+S\poly(\lambda,n)$ local bit work. The part depending
on $T$ on the garbler side is public computation before input selection.
\end{proposition}

The next sections prove Proposition~\ref{prop:lift}. We first describe
the central sampler of the core, the two labels per bit and the owner
tokens. We then show how to simulate one selection and distribute the
sampler.

\section{Authenticating a public trace}\label{sec:trace}

The evaluator sees the entire computation of $P_C$, including all its input
bits. The secrets to protect at this stage are the means of authenticating
a different result. The construction uses the algebra of
\cite[Section~3]{LCWR}, with a binary tree and three independently keyed
copies of the same digest. We give the details since the number of hints,
their reuse and the order in which the keys disappear from the simulation
are important.

\subsection{The digest and the two kinds of labels}
Pad the trace to $L2^\gamma$ positions, taking the least $\gamma\ge1$ that
fits the initial packets and one position for each NAND gate after
constant-factor Boolean compilation. Reserve a position for the constant
one. In the vector $P$ of clear trace bits all positions for uncomputed
gates and all padding are zero. Let $m=2L$. Put $g=(1,2,\ldots,2^{L-1})^t$
where the entries are consecutive powers of two. Let $d(a)$ list the $L$
binary digit polynomials of an element of $R_q$, using representatives
in $[0,q)$ coefficientwise. Thus $d(a)^t g=a$. For a vector $a$ write
$D(a)$ for the matrix with rows $d(a_i)^t$.

Choose independent uniform public $a_i\in R_q$, $1\le i\le m$, and set
$b_i=d(a_i)$. The hash of two adjacent length-$L$ lists, concatenated as
$z$, is
\[
                  H_0(z)=\sum_{i=1}^m b_i z_i .
\]
Use this same map at every node for $\gamma$ levels to obtain $H(P)\in R^L$.
We can work over the integers and reduce as needed. The column $H(e_j)$
of a position uses only one path. The evaluator maintains the node values
and updates one path per insertion. This storage lets it answer the reads
below without scanning the trace again.

Put $p=2^{u^3}$, $\Delta=q/p$. Write $[\,\cdot\,]_a$ for the canonical
coefficient lift from $R_a$. An exact pair for $x\in R$ under $s$ consists
of an offset $k$ uniform in $R_p$ and the label $l=k+sx\bmod p$.
The garbler uses $k$ and the evaluator uses $l$. A lift is successful when
$[l]_p-[k]_p=sx$ in $R$. A noisy pair $(A,E)$ has entries in $R_q^L$ and
satisfies
\[
                     E-A=sxg+\eta\pmod q .
\]
Multiplying both lifts by $g$ gives a noisy pair with zero error on a
successful lift. An error bound always refers to an integer representative.
All keys and errors below are independent draws from the prescribed
distributions unless a key is reused explicitly.

\para{Initialization}
Write $H_j(z_j)$ for the contribution of packet $j$ on its own positions.
In each of three independent copies, with its own key $s$, choose
independent uniform $r_1,\ldots,r_J\in R_p^L$ and set $r_0=0$.
Attach to the clear packet the vector
\begin{equation}\label{eq:init}
                  r_j-r_{j-1}+s H_j(z_j)\pmod p .
\end{equation}
Use the same partial sums for the two possible values at a selectable
position. Only one packet and its attached labels will be delivered there.
Summing the delivered vectors gives the first digest label, with offset
$r_J$. A fixed packet and all its labels belong to the core. The two
selectable versions are kept separately. The offset differences are
jointly uniform, by the inverse map of taking partial sums.

\subsection{Three operations}

\para{Key change}
To change a noisy pair under $s$ to one under $t$, generate a uniform
$a\in R_q^L$ and a hint $c=sa+e-tg$. The parties form
\[
             A'=D(a)A,\qquad E'=D(a)E-xc .
\]
The new error is $D(a)\eta-xe$. The evaluator knows $x$. The garbler
uses just $D(a)$. For distinct target keys take independent bases and
errors, and reuse a particular change for all values in its designated
list.

\para{Product}
For exact pairs $(k,l),(k',l')$ for $x,y$ under independent keys $s,s'$,
use the canonical lifts in all products. Take a new target key $w$ and
a uniform $a\in R_q^L$. Generate
\[
 c_0=sa+e_0,\qquad c_1=s'a+e_1,\qquad c_2=s'c_0+e_2-wg .
\]
The resulting pair is
\begin{equation}\label{eq:product}
 A=-kk'a,\qquad E=xl'c_0+ylc_1-xyc_2-ll'a .
\end{equation}
Substitution of $l=k+sx$ and $l'=k'+s'y$ gives difference
$wxyg+xk'e_0+yl e_1-xy e_2$. Use the same four vectors for all pairs
of digest coordinates in one layer.

\para{Reading a child}
Suppose there are noisy pairs for all $L$ entries of $H_0(z)$ under $s$.
We want pairs under a new key $t$ for a chosen half of $z$. For each
$j\in\{1,\ldots,m\}$ sample a uniform $L$-by-$L$ matrix $U_j$ over $R_q$,
a small error matrix $F_j$ and small error columns $e_{ji}$, and publish
the bases and the columns
\begin{equation}\label{eq:read}
           C_{ji}=(sU_j+F_j)b_i+e_{ji}-{\bf1}_{i=j}tg
                  \quad (1\le i,j\le m).
\end{equation}
Replace each entry of $U_j$ by its transposed digit vector to get
$\overline U_j$ of size $L$ by $L^2$. Stack the $L$ input pairs to
form columns $A,E$ of length $L^2$. The $j$-th output pair is
\[
        A'_j=\overline U_j A,\qquad
        E'_j=\overline U_j E-\sum_i C_{ji} z_i .
\]
Indeed its error is
$\overline U_j\eta-F_jH_0(z)-\sum_i e_{ji}z_i$ by digit reconstruction.
The evaluator uses the stored preimage $z$ of this node.
Use the same block for every node at a given distance from the root in
one descent. Each level of the descent has a fresh target, which becomes
the next source. In particular, $j$ addresses one coordinate of a pair
of lists, independently of the position of the node in the tree.

\subsection{An entire layer}

At the start of a layer put $v=H(P)$. The three exact vectors for $v$
have independent keys and offsets. Use one for the carry and the other
two for left and right inputs. Choose three new keys for the following
boundary. Lift the carry, multiply by $g$ and change to each new key.

Apply~\eqref{eq:product} to obtain noisy pairs for $v\otimes v$.
To compute a product $P_iP_j$, first read position $j$ in every row
of the tensor. For row $a$, supply the node preimages on that path
multiplied by $v_a$. The hash is linear, so these are exactly the
preimages for a digest of $v_aP$. The result is a pair for $v_aP_j$.
Stack these $L$ results and read position $i$, now weighting the
preimages by $P_j$. This gives the required product pair. All requests
in the layer use the same sequence of $2\gamma$ reader blocks. The
garbler maps use neither the weights nor the clear wire values.

Use a read with both addresses equal to the constant location to obtain
one. For a NAND subtract the desired product from this pair. Change the
result to each new digest key, using a common change per target. For
gate position $b$ multiply each resulting pair by the public column
$H(e_b)$ and add to the respective carried digest. Read the old tree
throughout this layer. The evaluator updates it only after these reads
are finished. The resulting three noisy vectors describe the new digest.

\para{Refresh}
For each coordinate separately choose a uniform $\alpha\in R_q$ and an
independent uniform next offset $k^+\in R_p$. Let $*$ denote the
coordinate at which $g_*=\Delta$. Put
$R_\alpha(a)=\floor{[a+\alpha]_q/\Delta}\bmod p$ coefficientwise.
The garbler sends the shift and correction, and the evaluator computes
the new label by
\begin{equation}\label{eq:refresh}
        d^+=R_\alpha(A_*)-k^+\pmod p,\qquad
        l^+=R_\alpha(E_*)-d^+\pmod p ,
\end{equation}
where only the first expression $d^+$ is sent and the second is computed
by the evaluator. The intended next label is $k^++s x\bmod p$ for the
new key $s$ and value $x$.

\para{Terminal layer}
One more product and two descents suffice for every requested result bit
$z_i$ of $P_C$, using the bit and the constant one as addresses. For
\emph{each occurrence} in a private decoder, change to a fresh target
$t_i$ with independent fair binary coefficients, then refresh with its
own independent offset $k_i$. These targets are never source keys.
Repeated uses of the same result in different decoders have distinct
targets, offsets and shifts. No new carry is needed.

\subsection{The public matrix}\label{sec:matrix}

For one ordinary layer with carry, left and right offsets $k^c,k^l,k^r$,
form the list
\[
  X=\bigl( ([k^c_a]_p)_{a=1}^L,\
     ([k^l_a]_p[k^r_b]_p)_{1\le a,b\le L}\bigr)\pmod q .
\]
The $3L$ garbler entries $A_*$ in~\eqref{eq:refresh} equal $M_dX$ for
a public $3L$-by-$(L+L^2)$ matrix $M_d$ over $R_q$. For the terminal
layer use one row per decoder input occurrence, grouped by owner port.

To prove this identity, start with the offsets in the carry and the
products in~\eqref{eq:product}. Every subsequent garbler operation is
a sum, a projection or multiplication by a known ring element or
matrix. The digit decompositions are of public bases only. Even the
weighted reads use the weights only in the evaluator's subtraction.
Consequently the coefficients depend on the wiring, digest bases and
the uniform bases of the changes, products and reads. They are independent
of the secret data, including the other hint columns and the shifts.
The next layer starts from independent offsets, so all matrices can be
computed in parallel before any secret computation on $X$.

One can evaluate the garbler formulas on each coordinate vector in place
of $X$. There are $L+L^2$ such evaluations. The cost per gate, per layer
boundary and per terminal occurrence is polynomial in $L$ and $\gamma$
ring operations. Both quantities are polylogarithmic. To append a gate
use its one digest column, computed along a path. In particular a long
layer never requires the secure computation to read the list of its
gates. The comparison and evaluation of $M_d$ have polynomial size in
$\lambda,n$. The canonical lifts and products defining $X$ are performed
on secret records \emph{inside} this computation. Lifting individual
shares would in general give the wrong value.

\section{Private decoding and correctness}\label{sec:private}
For every output port $j$, choose two independent uniform $\lambda$-bit
tokens $A_{j,0},A_{j,1}$. The owner receives the ordered pair privately.
A fresh private garbling per port computes
\[
       (c,sk,A_0,A_1)\longmapsto A_{\mathsf{Dec}(sk,c)} .
\]
Here $c$ stands for the requested public result bits and $sk$ for the
appropriate secret decryption key. Hardwire only the public topology.
The key and the two tokens enter through their selected private input
labels. These labels and the garbled tables belong to the core.

\begin{lemma}\label{lem:yao}
For any fixed polynomial-size Boolean decoder there is a private
one-use garbling with $N$-bit input labels such that its tables and
all labels for one input are jointly simulatable from the output
string and public topology under the PRG assumption.
\end{lemma}
\begin{proof}
We spell out a point-and-permute version of Yao garbling
\cite{Yao,LP}. Use a fresh random permutation bit $\pi_w$ on each
wire $w$. The label for bit $b$ has an independent $(N-1)$-bit seed
and the visible bit $\pi_w\oplus b$. Expand each seed to a list of
$N$-bit pads indexed by outgoing gate-input occurrence and the visible
bit at the opposite input. For each binary gate and each input pair
put the correct output label, XORed with the two corresponding pads,
at its pair of visible bits. Distinct occurrences, including the two
uses of a repeated input, have distinct pad positions. Reveal the output
permutation bits. Constants can be extra fixed private input bits.
The evaluator can compute the active row at each gate.

Fix the input. In topological order replace expansions of seeds of
inactive labels by independent uniform pads. For an input wire its
inactive seed is never given out. For an internal wire, the only
rows that would contain its inactive seed are inactive rows of the
producing gate. Each such row already has a uniform pad unique to it,
so it may first be replaced by an independent uniform string. This
justifies the next PRG change without knowledge of the challenged
seed. At the end all inactive rows are independent uniform. A simulator
draws independent active seeds and visible bits, creates only the
active rows from them, and chooses the output permutations so that the
visible outputs decode as requested. All output wires may be made
distinct by copies. This proves the joint claim, including the case
of shared internal wires.
\end{proof}

\para{Link to the public computation}
For a decoder input occurrence $i$ coming from a public bit $z_i$, let
$K_{i,b}$ be its two private garbling labels. Put in the core the two
strings
\begin{equation}\label{eq:bridge}
          B_{i,b}=K_{i,b}\oplus[k_i+t_i b]_2,\qquad b=0,1 .
\end{equation}
The last expression denotes the $N$ coefficient parities. Because
$p$ is even, reducing first modulo $p$ does not change them. The
evaluator knows $z_i$ and its terminal label $l_i$ and obtains the
selected $K_{i,z_i}$ by XOR with $[l_i]_2$. The evaluator sends the
resulting decoder token to the owner. The owner outputs the unique
matching index and otherwise aborts. Each port accepts a single
candidate in the prescribed session.

\begin{lemma}\label{lem:correct}
The complete prescribed evaluation is correct except with negligible
probability. The joint distribution changes negligibly if each refresh
in the delivered data is computed from the prescribed evaluator state
as in~\eqref{eq:reverse} below.
\end{lemma}
\begin{proof}
Fix the public bases and the clear trace for the selected packets. In
the following bounds use the maximum absolute coefficient and
$\|xy\|_\infty\le N\|x\|_\infty\|y\|_\infty$ in $R$. Enlarge $B$ to
include one. With $\rho=Nm$, $H_*=\rho^\gamma$ bounds every digest and
every node value, and $Z=NH_*^2+H_*$ bounds all weighted preimages.
We have $\log_2 H_*=O(\log^2\lambda)$. In the prescribed execution a
fresh uniform offset wraps on lifting a given coefficient with probability
at most $NBH_*/p$. This applies also to the initial sum by~\eqref{eq:init}.
A union bound over polynomially many coefficients suffices.

On successful lifts a product starts with error at most
$N^2 B H_*(2p+H_*)$. A reader takes a bound $E_0$ to at most
\[
            NL^2 E_0+NmZ(NL+1)B.
\]
Indeed, the digit row has $L^2$ binary polynomials, and one may bound
the $F_j$ term by expanding the hash once. Apply this estimate
$2\gamma$ times. Double for NAND subtraction, then use
$NL E_0+NZB$ for a change of key. The carry starts at zero error and
uses one change. Applying the digest to the vector of new contributions
costs at most another factor $\rho^\gamma$ by the same coefficient
bound as for $H_*$. Thus all errors before refresh have size at most
$p\,2^{O(\log^2\lambda)}$. There is no factor for the number of layers
in this recurrence.

For the probabilistic step, define a second execution in which the
label after every refresh is the intended $l^+=k^++sx\bmod p$. In
place of the garbler correction send
\begin{equation}\label{eq:reverse}
                     R_\alpha(E_*)-l^+\pmod p .
\end{equation}
Before the fresh shift, $E_*-A_*=\Delta sx+\eta_*\bmod q$ on the
prescribed trace. The two corrections differ on a coefficient only
if its low residue crosses a multiple of $\Delta$ after adding the
error. This costs at most $|\eta_*|/\Delta$ by uniformity of that
residue. Reduction modulo $q$ affects the quotient only by a multiple
of $p$. The bound holds before conditioning on success at any later
refresh. Comparing the two executions up to the first discrepancy
and summing gives negligible error since $\Delta=2^{u^4-u^3}$. The
argument needs no independence among evaluations with shared hints.
Include the errors of encrypted evaluation and a token collision
probability at most $O\,2^{-\lambda}$, where $O$ counts output ports.
\end{proof}

\section{Simulation for one selection}\label{sec:sim}

We first consider a complete delivery, so that we can later remove fields
according to the delivery decisions. The public bases may be given before
selection. The owner token pairs can be sampled independently before
selection but are delivered only upon activation. Hidden record shares
are treated in Section~\ref{sec:protocol}.

\begin{lemma}\label{lem:sim}
For a fixed public circuit and any efficient choice of inputs after the
public bases, the complete evaluator view and corrupted owners' pairs
can be simulated given the corrupted output bits. The simulator can
also fix one string per honest output such that its test for acceptance
is equality with that string, up to negligible distinguishing advantage.
An accepted honest port has its prescribed bit except with negligible
probability.
\end{lemma}
\begin{proof}
We compare joint experiments, retaining inputs and even hidden token
pairs in the reductions until the indicated point. The simulated algorithm
at the end needs only the stated information. The honest trace is used
to define distributions, independently of the computation a corrupted
evaluator actually performs.

\para{Choosing the visible labels}
Apply Lemma~\ref{lem:correct}. For each of the three copies the vectors
in~\eqref{eq:init} for the selected packets are independent uniform by
the partial-sum bijection. Sample them directly. For every refreshed
coordinate, including terminal occurrences, sample the prescribed label
itself uniformly and implicitly recover its offset by subtraction. This
is an invertible change of variables conditional on the clear trace and
the keys. All corrections can now be computed by~\eqref{eq:reverse}
using just the evaluator formulas. There is no need to compute a secret
offset in a reduction, except for the terminal link, which can be formed
from $l_i,t_i,z_i$. Its two masks are $[l_i]_2$ and $[l_i]_2\oplus t_i$
in selected and unselected order.

\para{Removing the authentication keys}
Process the layers in forward order. Replace the carry hints from the
common source jointly by uniform columns using Ring-LWE with known
target shifts. For the product first replace $c_0$ under $s$, sampling
$s'$ to compute the two remaining hints. Now $(a,c_0)$ are independent
uniform bases. A joint challenge under $s'$ replaces $c_1,c_2$ with
the target shift in the latter known to the reduction.

For one reader depth, first replace all the hidden $sU_j+F_j$ by
uniform matrices using a single challenge with bases the entries of
all the $U_j$. Then change the visible rows one at a time. For one row
use challenge pairs $(a_i,w_i)$, setting the common digest bases to
these $a_i$. Choose a fresh uniform column $v$ of length $L$ and form
the entries $w_i+v^tb_i$ with the known target shift subtracted.
In the real case the row coefficient is $v+\xi g$ for challenge
secret $\xi$ and hence uniform conditional on the bases. In the random
case the entries are independent uniform. The hidden row is never
revealed. All other rows, previous or subsequent, use these same bases
and can be generated locally. This is the digit-row argument
of~\cite[Lemma~4.14]{LLL}.

After the last reader replace the outgoing key changes jointly, including
all terminal changes when treating the last layer. A key's incoming
hints have disappeared before that key becomes a challenge source.
The carry, left and right keys are sampled independently. Uniform bases required
from a challenge can be generated at public setup before the input
choice. For the second product hybrid the extra uniform basis $c_0$
remains unreleased until delivery. The simulator recomputes
\eqref{eq:reverse} even for synthetic hints. This order accounts for
the entire collection of uses of a hint, with polynomially many hybrids.

\para{Simulating the decoders}
The terminal targets now occur only in~\eqref{eq:bridge}. Conditional
on all selected labels and public bits, the unused masks are independent
uniform strings, one fresh $t_i$ per occurrence. Replace the unused
strings $B_{i,1-z_i}$ by independent uniform strings. The selected strings
can be computed from the selected private garbling labels. Apply
Lemma~\ref{lem:yao} to each decoder with its true output token, retaining
both tokens as auxiliary data in this hybrid. By correctness we may use
$A_{j,C(x)_j}$ except with negligible probability. Even two decoders
using a common secret key or the same ciphertext can be treated one
at a time because their private garbling coins and terminal masks are
independent.

At a corrupted owner's port, both tokens are known to the simulator
and it uses the corresponding corrupted output bit. At each honest
owner's port the selected token is an independent uniform string. The
other token has disappeared from the view and is independent of every
candidate the adversary can send in its one attempt. Count a collision
or a match to the hidden alternate token as an error, at cost at most
$2^{1-\lambda}$ per port. The simulator may therefore sample just the
selected string and use equality as the acceptance test. This argument
uses the complete simulated transcript even if the adversary later
chooses to see only some of its fields.

\para{Hiding the packets}
Only now replace the selected packets by encryptions of zero together
with their jointly generated evaluation data. Recompute the entire
public trace and all selected-label formulas on these packets, using
the already simulated output tokens even if the new plaintext output
differs. The encryption reduction never needs a decryption key. The
indistinguishability follows from the joint packet assumption with
auxiliary state generated before the encryption coins. The last
distribution requires no honest input bit. Applying any efficient
evaluation strategy to this view preserves the comparison.
\end{proof}

\section{Distributed preparation and one release}\label{sec:protocol}

We work first with bounded ideal calls. A call computes a specified
randomized function of bounded inputs, delivers the indicated private
outputs and permits abort. Selective loss of honest deliveries is allowed.
All inputs to a call
are fixed before its outputs. Each call uses an independent random tape.
All data have fixed public lengths, addresses, recipients and deadlines. Each party checks the
session identifier, batch, call and role of each message. We use one
instance of each call. The calls in a batch run in parallel.
To realize a randomized call with a deterministic circuit, each garbler
supplies an independent private tape as an extra input. The circuit
uses their XOR. An honest garbler's tape is fresh and hidden when
the inputs are fixed. The resulting distribution allows the usual
abort choice after the corrupted recipients see their results.

\subsection{Passing a short record between calls}

We use the following algebraic manipulation check as in
\cite[Lemma~6]{LCWR}. Pad a bounded string to an element $x$ of a binary
field $K$ of dimension at least $\lambda$ fitting the string. One can round the
required dimension up to a power of two and construct a fixed field
tower. Start with $c=1$ in $\mathbb F_2$. If $c$ has absolute trace
one, adjoin a root $v$ of $v^2+v+c$. This polynomial has no root
in the old field because $z^2+z$ has trace zero there. The relative
trace of $v$ is one, so $cv$ has absolute trace one in the new field.
The resulting binary basis and arithmetic have polynomial cost. A producer samples a uniform
private $a\in K$ and gives the garblers fresh additive shares of
\[
                            (x,a,a^3+ax).
\]
Use independent coins even for distinct records containing equal values.
A consumer reconstructs internally and checks the identity and padding
before using $x$. It checks all its inputs together and makes no use of
the other two coordinates after the check. A public input to a consumer
is compared for agreement among all garblers. A discrepancy or missing
input gives failure with no useful output. If the underlying call
requires a fixed format, use fixed dummy fields and a failure flag.

\begin{lemma}\label{lem:protect}
Across $Q_0$ record checks, replacing the check by rejection of every
nonzero aggregate change costs at most $2Q_0/|K|$ for a common field,
or the sum of the individual bounds for varying fields.
\end{lemma}
\begin{proof}
An additive change $(d,e,f)$ passes only if
\[
            ea^2+(e^2+d)a+e^3+ex+ed+f=0 .
\]
For a nonzero change this is a nonzero polynomial of degree at most two,
including the cases $e=0$ and $d=e=0$. Use a comparison execution in
which all nonzero changes are rejected. With at least one hidden share
the corrupted shares are jointly uniform independently of $x,a$. Even
conditional on $x$, the comparison execution reveals no further
information about $a$, since correct consumers ignore it and changed
inputs are rejected. This holds for repeated uses and choices depending
on earlier responses. Couple the two executions until the first different
response. Conditional on the comparison history, each possible first
discrepancy has probability at most $2/|K|$. Sum over the checks.
\end{proof}

\subsection{Preparation independent of the clients' bits}
\label{sec:batches}
Fix the public circuit. Only public bases and protected records are
delivered during the following preparation.

\begin{enumerate}
\item Generate the digest bases and the independent uniform arrays used
as bases in the products, reads and key changes. Generate the short
shared records for the encrypted evaluation keys' underlying secrets,
the initial and boundary authentication keys, offsets and all packet
partial sums. The initial digest offset in each copy is the last
partial sum. Generate one protected record for the last source of the
terminal changes. In general sample any value needed by multiple
consumers once, placing it in a separate record. Each call samples
independent local coins for the remaining data. The parties confirm
receipt by broadcast and compare public bases before proceeding.
The long public computation of Section~\ref{sec:matrix} can now be
performed by each garbler.

\item Each fixed packet call creates its encryption data and three vectors
from~\eqref{eq:init}. For an input port the same call creates both
options and both label sets. It uses its prescribed neighboring records
and initial keys. In the packed construction a transition needs at most
the old and new key records. Hash contributions can be evaluated from
the public digest bases and the bounded list of packet addresses. Keep
the outputs as protected records. For an interface with more than one
batch of packet generation, produce the packets first, then attach their
labels by protected calls.
\item In parallel with the packet calls, one consumer per ordinary layer
compares its public matrix and bases, obtains the prescribed boundary
records, and generates the layer hints, matrix products and refresh
corrections. Internal reader secrets are local to that call. In the same batch a further call generates
the terminal product and all $2\gamma$ reader blocks. It uses the last
boundary keys, with the common terminal source record as the target
of its last reader. It retains the resulting hints as protected records.
For each output port a
separate consumer uses this source, the last boundary offsets, its public
matrix rows, and the decryption key record to generate its terminal
changes, corrections, bridges, private garbling and owner token pair.
It uses its own fresh coins. All these outputs are protected. No
consumer needs the evaluated value of any wire, or a hint produced
by another consumer in this batch.
\end{enumerate}

At each internal boundary require a public completion signal from every
garbler before use of the records. An honest garbler signals failure
for any missing or invalid local result. Abort on any failure or missing
signal. All these decisions precede release. For example a corrupted
garbler that has discarded a valid share can still choose abort or submit
a changed share, subject to Lemma~\ref{lem:protect}.

\para{Distribution of the stored core}
Project the final records onto the shares of their first coordinates
and omit padding positions. Conditional on the centralized sampled
components their distribution is independent uniform XOR sharing of
each component subject to its sum. This holds for the core, both labels
per port and all token pairs, even though the underlying values are
correlated. Indeed the fresh sharing randomness is independent for every
component, and the projection is a surjective binary linear map onto the
message coordinates. Given the corrupted shares, the remaining shares
are uniform subject to the residual XOR. The same statement in the
comparison protocol holds on completion because its abort decisions
can be reproduced from public fields, corrupted shares and the schedule.
The protocol retains the check coordinates and keeps honest shares
private. Plain exported shares by themselves would give no enforcement
of one selection or correct opening.

\subsection{Selection, delivery and simulation}
Each owner records its bit once per input in a dedicated call returning
a protected record. Require another completion barrier. No core field or
label has yet been released. In a final parallel batch, the input
consumer checks the choice and both prepared alternatives and releases
only the selected one to the evaluator. Fixed core consumers deliver
their checked values to the evaluator. Each owner privately receives
its ordered token pair. An external evaluator can participate as a
recipient without inputs in just the final delivery calls. It submits
no records. This uses the same malicious backend on at most $n+1$
participants with at least one honest party.

An honest evaluator with incomplete delivery withholds all returns.
Otherwise it evaluates and sends one token per port in a fixed return
round. The owners decide simultaneously after the deadline. A missing
pair or candidate, invalid token or ambiguous match gives failure at
that port. There is no verification service after release.

\begin{proof}[Proof of Proposition~\ref{prop:lift}]
Apply Lemma~\ref{lem:protect}. In the comparison protocol, any accepted
record has its intended value. Agreement on a public parameter or matrix
forces the correct value because some garbler is honest. In a consumer
that reaches its check, the aggregate change is known to a simulator
by comparing the corrupt submissions to the simulated corrupted shares.
The simulator samples the public bases and independent uniform corrupted
shares for every record. These have exactly the required law conditional
even on the underlying secret values. It can simulate the preparation
and its barriers before obtaining any client choices. It learns the
corrupted choices once, at their recording calls. A missing input or
early failure can be handled by global abort. In each hybrid, run the
entire prefix using the required public bases, simulated corrupted
shares and the actual selection strategy. If it stops early, retain
that view and stop. We compare these unconditional experiments. No
reduction samples bases conditioned on successful preparation.
Given the bases, this prefix of the comparison execution is independent
of the packet sampler's coins.

Upon successful input recording the simulator obtains the corrupted
output bits from the ideal functionality. Apply Lemma~\ref{lem:sim} to
prepare a complete evaluator view, the corrupted owners' pairs and
the selected honest-port strings. This view is sampled before simulating
any adversarial choice of delivery loss. In the comparison execution a
final call either produces its prescribed fields or fails. Fresh shares
and the separate checks permit the simulator to implement this rule
even if different calls receive different submissions for one record.
It removes the appropriate fields in the actual delivery order. An
incomplete view of a corrupted evaluator is thus simulated as a projection
of the complete view, even for choices depending on fields already seen.
An honest evaluator's return on complete delivery is the prescribed
string at every port, except for the correctness error. An authenticated
return cannot be changed by another party. For a corrupted evaluator,
test candidates at honest ports by the equality rule of
Lemma~\ref{lem:sim}. Request suppression for exactly the honest ports
lacking their pair or a valid return. All choices of suppression precede
the clients' external decisions. This gives the required simulation.
Parallel composition with~\cite[Theorem~3]{IPS} using distinct
identifiers realizes the calls under the stated assumptions.

The $O(S)$ bounded calls include the whole family of secret nonlinear
operations, comparisons, deliveries and owner tokens. Public bases can
be grouped by layer or output. Every such group has size polynomial in
$\lambda$ since $L,\gamma$ are polylogarithmic. A bounded call fits a
circuit of size $\poly(\lambda,n)$ and communicates at most that order
of bits including OT, broadcast and protected records. Only a constant
number of sequential batches are used. Client choices, final delivery
and token returns cost $S\poly(\lambda,n)$ even if one party owns all
ports.

The evaluator stores a tree and performs a polylogarithmic number of
ring operations per public gate, plus initialization, boundary and
output work. The public matrix computations satisfy the same bound by
Section~\ref{sec:matrix}. One ring product costs $\soft(N)$ bit
operations by fast integer multiplication with coefficient spacing
large enough to avoid carries, followed by folding modulo $X^N+1$.
Coefficient lengths here are polylogarithmic. The deterministic public
trace is also evaluated locally. This proves the asserted costs.
\end{proof}

\section{Packed evaluation with long wires}\label{sec:packed}

The garblers need a Boolean circuit for the entire encrypted computation.
Its depth determines how many layers they must prepare, and its size
determines their local work.  They must also generate the evaluation
key in small pieces.  We give simultaneous bounds on all three costs.

\begin{theorem}[Packed evaluation]\label{thm:packed}
Let $C$ have $G$ binary gates, depth $D$, $I$ input bits and $O$ output
bits, all polynomially bounded in $\lambda$.  Allow arbitrary fan-out.
Take $N$ to be the least power of two at least $\lambda$.
Write $R=\mathbb Z[X]/(X^N+1)$ and $R_a=R/aR$, and set
\[
 u=\ceil{\log_2(\lambda+2)},\qquad L=u^4,\qquad q=2^L.
\]
Assume decisional Ring-LWE over $R_q$ for polynomially many samples
with a common small secret and independent errors.  The secret and
error distributions are efficiently samplable and their coefficients
are bounded in absolute value by $B=\poly(\lambda)$.

For all sufficiently large $\lambda$, setup produces two ciphertext
options per input bit, fixed evaluation data and a final secret key.
There is a deterministic public fan-in-two NAND circuit $P_C$ with
\[
 \begin{aligned}
 T&=\widetilde O\bigl(G+N(D+I+O+1)\bigr)
     &&\text{gates},\\
 h&=\widetilde O(D+1)
     &&\text{depth},\\
 J&=\widetilde O(I+D+1)
     &&\text{input packets}.
 \end{aligned}
\]
The packets contain one selected option per input and the evaluation
data, in all $\widetilde O(N(I+D+1))$ bits.  For any one prescribed
selection, their joint distribution is computationally
indistinguishable from that for the all-zero input.  The comparison
excludes the unselected options and the final secret key.

For each output port, $P_C$ returns $2NL$ bits from which a
$\poly(\lambda)$-size circuit with the final key recovers the correct
output exactly.  Setup takes $O(J+1)$ calls of size $\poly(\lambda)$
in two batches on protected records.  The public compiler takes
$\widetilde O(G+N(D+I+O+1))+\poly(\lambda)$ bit operations.
\end{theorem}

Gentry, Halevi and Smart~\cite{GHS} obtained polylogarithmic overhead
for homomorphic evaluation of circuits of average width $\Omega(\lambda)$.
We use their packed permutations and refresh strategy.  The routing
argument in the proof of their Theorem~1 takes the inputs of a level
from the preceding level.  Copying every live wire through all
intervening levels can cost quadratic work.  We route each occurrence
through one intermediate node and share refresh data across all
occurrences with the same sender and receiver.  We then implement
refresh on encrypted bit planes and count the Boolean gates that
execute this implementation.

\subsection{Routing wire occurrences}

Assign time $0$ to the inputs, times $1,\ldots,D$ to gates by longest
path, and time $D+1$ to the output ports.  Count each gate input and
each output port separately.  Constants can be supplied locally, so
there are at most $2G+O$ occurrences to route.  Put the times in order
on the first $D+2$ leaves of a complete binary tree of height
$\ceil{\log_2(D+2)}$.  Remove empty subtrees and contract any node
with only one child.  Visit each internal node after its left
subtree and before its right subtree.  For an occurrence from time $i$
to time $j>i$, the lowest common ancestor of the two leaves is visited
strictly between them.  Send the value from $i$ to that ancestor and
from there to $j$.

An array has $N$ slots.  Each ordered pair of communicating nodes
uses one bundle of arrays, with padding only at the end.  A leaf
communicates with each of its ancestors in at most one direction.
Thus there are at most $(D+2)\ceil{\log_2(D+2)}$ bundles.  Each
occurrence occupies two slots in total across the bundles, one on each
leg of the route.  The number of arrays sent is at most
\[
 \frac{2(2G+O)}{N}+(D+2)\ceil{\log_2(D+2)}.
\]

An internal node permutes the incoming values into outgoing bundles.
A gate level aligns its two lists of operands in separate arrays,
computes its gates in parallel, makes one copy per outgoing occurrence
and permutes the copies into bundles.  The input and output leaves
use one array per external bit, putting that bit in slot zero.
An output that occurs several times has one destination per occurrence.
Public masks clear padding before every transfer.

At a node use space for its incident arrays, its local inputs and
outputs and a constant number of work arrays per group of $N$ gates,
allowing one short final group.  Round the total up to a power of two,
with at least one array per node.  The sum of these capacities over the
$2D+3$ nodes is
\begin{equation}\label{eq:packed-capacity}
 O\bigl((G+O)/N+(D+2)\log(D+2)+I+O\bigr).
\end{equation}
This allows the input and output layouts of a permutation to have
different amounts of padding.

For completeness, a Bene\v{s} network on $m$ slots, a power of two,
permutes them in $O(\log m)$ layers.  Each layer can swap disjoint pairs
whose addresses differ in one specified bit.  Pair the source and
destination addresses along that bit.  Draw an edge between the
respective pairs for each requested transfer.  This degree-two
bipartite multigraph is a union of even cycles.  Alternating colors
on each cycle sends exactly one member of each pair through each
of two half-size networks.  The first and last layers implement
these choices, and recursion programs the whole network in
$O(m\log m)$ operations on addresses.  We can complete any partial
bijection arbitrarily on unused slots.

To copy a value $r$ times, reserve a consecutive range of $r$ slots
for it and permute one copy to the first slot.  Use disjoint ranges for
all values with positive multiplicity.  Once up to $2^a$ slots of
each range are filled, copy the filled prefix forward by $2^a$,
stopping at the end of the range.  The simultaneous copies are a
partial bijection.  Permute a second copy of the array contents and
use a mask to retain the old entries outside the new positions.
Doubling and the final permutation take $O(\log^2 m)$ layers in all.

\subsection{Slots, encryption and key changes}

Use a separate packing prime $\pi\equiv 1\bmod 2N$.  Linnik's
theorem~\cite{Linnik} gives such a prime of size $N^{O(1)}$.
Trial division and exhaustive search for a primitive $2N$-th root
$\zeta\in\mathbb F_\pi$ take polynomial time once.  In particular
$\pi>2N$.  Evaluation at the $N$ distinct roots of $X^N+1$ gives
an isomorphism $\Phi$ from $R_\pi$ to $\mathbb F_\pi^N$.  Order the
slots by
\[
 \Phi(m)_{bN/2+j}=m\bigl(\zeta^{(-1)^b5^j}\bigr),
 \qquad b\in\{0,1\},\quad 0\le j<N/2 .
\]
The powers of five run through the residues congruent to $1$ modulo
four in $(\mathbb Z/2N)^\times$, since
$v_2(5^{2^k}-1)=k+2$ by repeated squaring.  Negating these residues
supplies the remaining odd exponents.

Write $\sigma_r$ for the automorphism $X\mapsto X^r$ for odd $r$,
with exponents taken modulo $2N$.
Then $\sigma_{-1}$ toggles $b$, and $\sigma_{5^d}$ shifts $j$ by $d$
cyclically.  A layer that can toggle bit $a$ of $j$ selects in each
slot between the original array and the two shifts by $\pm 2^a$.
A layer acting on an address bit above the slot index selects between
two arrays.  Selection uses disjoint public masks, encoded by
$\Phi^{-1}$.  All arrays in a layer use the same list of at most two
automorphisms.  Any binary Boolean gate on bits $x,y$ is a linear
combination of $1,x,y,xy$ over $\mathbb F_\pi$, with coefficients
that can vary by slot.  Thus a routing layer or a gate level takes
constantly many stages of packed arithmetic.

\paragraph{Encryption.}
Take $\delta=q/\pi$ in the rationals.  Write $[\,\cdot\,]_a$ for the
coefficientwise representative in $[0,a)$ and
$\operatorname{rnd}(x)=\floor{x+1/2}$ for coefficientwise rounding.
For a message $m\in R_\pi$, a key $s$ and independent fresh uniform
$a\in R_q$ and error $e$, use
\[
 (c_0,c_1)=\bigl(\operatorname{rnd}(\delta[m]_\pi)-as+e,\ a\bigr)
 \pmod q .
\]
For a public message use $(\operatorname{rnd}(\delta[m]_\pi),0)$
modulo $q$.  At the input leaf encrypt both choices for each port
with independent coins under the same initial key.  The intended
array for choice $x$ is $(x,0,\ldots,0)$.

Use the maximum coefficient norm, so that
$\|vw\|_\infty\le N\|v\|_\infty\|w\|_\infty$.
For canonical ciphertext representatives the invariant is
\begin{equation}\label{eq:packed-phase}
 c_0+c_1s=\delta W+\eta,\qquad W\in R,\quad
 W\bmod\pi=m,\qquad \|\eta\|_\infty\le H<\delta/2 .
\end{equation}
The equality holds over the rationals.  A change of representatives
by multiples of $q$ changes $W$ by multiples of $\pi$ since
$q=\pi\delta$.  Fresh ciphertexts satisfy the invariant with
$H=B+1$.  To decrypt, set $A=[c_0+c_1s]_q$, compute
$\operatorname{rnd}(A/\delta)\bmod\pi$ and apply $\Phi$.
The strict error bound guarantees exact recovery.

\paragraph{Arithmetic.}
Addition or subtraction gives error at most $2H$.  An automorphism
is a signed permutation of coefficients.  It preserves the bound and
changes the key to $\sigma_r(s)$.
For multiplication we use the scale-and-round operation of Fan and
Vercauteren~\cite{BFV}.  Form
\[
 \sum_{i=0}^2 f_iY^i=(c_0+c_1Y)(c'_0+c'_1Y)\quad\text{in }R[Y].
\]
For each $i$, compute $\operatorname{rnd}(\pi f_i/q)$ \emph{before}
reducing modulo $q$.  For a canonical input pair,
\eqref{eq:packed-phase} gives
$\|W\|_\infty\le K=\pi(1+NB)+1$.  Before rounding, evaluation at
$s$ gives
\[
 \delta WW'+W\eta'+W'\eta+\eta\eta'/\delta .
\]
Here $WW'\bmod\pi=mm'$, as required.  The three rounding
errors multiply $1,s,s^2$, respectively, so the error is at most
\begin{equation}\label{eq:packed-error}
 2NKH+NH^2/\delta+(1+NB+N^2B^2)/2 .
\end{equation}

\paragraph{Changing the key.}
Use an independent key $s'$ for the next arithmetic stage.
For each old term $v$ needed by the stage and $0\le a<L$, provide
a pair
\[
 U_{v,a}=(2^a v-r_{v,a}s'+e_{v,a},\ r_{v,a})\pmod q
\]
with independent uniform $r_{v,a}\in R_q$ and fresh errors.
The terms are $s$ for an ordinary result, $s,s^2$ for a product,
and $\sigma_r(s)$ for an automorphism.  Index the pairs by these
formal expressions regardless of the sampled keys.  Write a result's phase as
$d_0+\sum_v d_vv$.  If $d_{v,a}$ is the polynomial of bits in
position $a$ of $[d_v]_q$, the new ciphertext is
\[
 (d_0,0)+\sum_v\sum_{a=0}^{L-1}d_{v,a}U_{v,a}\pmod q .
\]
The new phase equals the old phase modulo $q$ plus
$\sum_{v,a}d_{v,a}e_{v,a}$.  This adds error of norm at most $2LNB$.
An idle array uses the ordinary key change.  At each stage all arrays
share the same pairs, including the pairs for any parallel shifts.
The error bounds hold deterministically under this sharing.

\subsection{Refreshing an incoming array}

At every receiving node, decrypt all incoming arrays homomorphically
in parallel.  For each incoming bundle, supply $L$ fresh encryptions
under the receiving node's initial key.  In encryption $a$, slot $j$
holds bit $a$ of coefficient $j$ of the sending node's final key
reduced modulo $q$.  We call such an array a bit plane.  All
ciphertexts of the bundle use these same encrypted planes.

The incoming ciphertext $(c_0,c_1)$ is available to the evaluator.
It converts its coefficient bit planes to public messages using
$\Phi^{-1}$ and the public encryption rule.  These conversions depend
on the incoming ciphertext bits and are part of $P_C$.  The encrypted
computation now starts with fresh encryptions of the old key bits
and public encodings of the ciphertext bits.  It computes
$A=[c_0+c_1s]_q$, rounds the plaintext coefficients and converts
them to slots.  We give the details because the depth of this
computation determines how large $q$ must be.

\paragraph{Convolution.}
For each pair of bit planes of $c_1$ and $s$ at positions $a,b$
with $a+b<L$, compute their product in $R_\pi$ as follows.
The logical coefficient at position $j$ is stored in slot $j$.
For vectors $v,w$ of these bits, multiply entry $j$ of each by
$\zeta^j$, take length-$N$ Fourier transforms over $\mathbb F_\pi$
with root $\zeta^2$, multiply pointwise, invert the transform and
multiply entry $j$ by $\zeta^{-j}$.  This gives the negacyclic
convolution since $\zeta^N=-1$.  Each integer coefficient lies
between $-N$ and $N$, so the centered residue modulo $\pi$ gives
its exact value.

Represent a residue of $\mathbb F_\pi$ by
$w_0=\ceil{\log_2\pi}$ bit planes, one encrypted array per bit.
The transforms operate on these bits with Boolean gates realized by
packed arithmetic.  A radix-two butterfly obtains its partner by
toggling one address bit and uses public multipliers indexed by the
slot.  Bit reversal takes one permutation network per transform.
For $w_0$-bit words, addition, subtraction and comparison have depth
$O(\log(w_0+1))$.  Indeed, each bit acts on the incoming carry by
$c\mapsto g\lor(d\land c)$ for two bits $g,d$, and balanced trees
compose these maps for all prefixes.  A schoolbook product adds
$O(w_0)$ shifted rows, and long division reduces it using $O(w_0)$
comparisons and conditional subtractions on $O(w_0)$ bits.  A
butterfly therefore has depth $O(w_0\log(w_0+1))$ and uses
$\poly(w_0)$ operations on arrays.  All plane pairs run in parallel
with the same shifts.  The transforms take
$O(\log N\cdot w_0\log(w_0+1))$ arithmetic stages.

\paragraph{Rounding and decoding.}
Compare the convolution residues to $(\pi-1)/2$ to convert them to
signed coefficients modulo $q$.  Shift the contribution of planes
$a,b$ left by $a+b$ bits and add all contributions to $c_0$ modulo
$2^L$.  A balanced tree of carry-lookahead adders has depth
$O(\log^2 L)$ for these $O(L^2)$ summands.  For each coefficient of
$A$, evaluate
\[
 \floor{\frac{\pi A+q/2}{q}}\bmod\pi .
\]
The numerator fits in $L+w_0+1$ bits.  Another tree adds the
shifted rows for multiplication by $\pi$ and the rounding constant.
Division by $q$ is a shift and the result is at most $\pi$, so one
conditional subtraction suffices.  To apply $\Phi$, twist the
coefficient array by $\zeta^j$, perform a forward transform with
root $\zeta^2$, and permute from exponent order $2j+1$ to the
specified slot order.  Each slot now holds a bit because the
sender cleared its padding.  Retain the low bit plane.

\paragraph{Error over a node.}
The number of consecutive arithmetic stages from these fresh
encodings through the last local gate, copy or permutation is
\[
 O\bigl(\log N\cdot w_0\log(w_0+1)+\log^2 L+\log^2 m\bigr)
   =O\bigl(u^2\log(u+1)\bigr)
\]
for $m$ workspace slots at the node.  Here $m$ is polynomial in
$\lambda$.  The input leaf obeys the same bound starting from its
fresh input ciphertexts.  As long as $H<\delta/2$, the quadratic
term in~\eqref{eq:packed-error} is at most $NH/2$.  Thus each
stage multiplies an upper bound on $H+1$ by at most a fixed
polynomial in $\lambda$.  Starting at $B+1$, the resulting bound
has logarithm $O(u^3\log(u+1))$, strictly below
$\log_2(\delta/2)=u^4-\log_2\pi-1$ for sufficiently large $\lambda$.
Induction gives~\eqref{eq:packed-phase} at every stage.  The incoming
error affects only whether decryption gives the correct bits.
The new error bound starts afresh because the old ciphertext enters
as public data.  Inducting over the node order proves correctness.

\subsection{The Boolean trace and its setup}

\begin{proof}[Proof of Theorem~\ref{thm:packed}]
We first count gates for the evaluator's operations on ciphertexts.
A product in $R$ of two canonical representatives of $R_q$ can use
the same bit-plane convolution as above, now as an ordinary Boolean
circuit on clear bits.  Use \emph{all} $L^2$ pairs, including
$a+b\ge L$, since the scaled product requires the high bits.
Each pair uses $O(N\log N)$ butterflies on $O(\log\pi)$-bit words.
Recombining the signed convolutions takes $2L+O(\log N)$ bits per
coefficient, including the sum of two products in the middle
coefficient of a ciphertext product.  Multiplication by $\pi$ and
signed rounding by a power of two still use $O(L+\log N)$ bits.
The size is $\widetilde O(N)$ and the depth is polylogarithmic.
Digit decomposition, key changes, automorphisms, public encodings
and inverse transforms for masks obey the same bounds.

At each node the refresh program uses $\poly(u)$ array operations
per incoming array.  Local gates, permutations and forwarding idle
arrays use $\poly(u)$ operations per workspace array.  Multiplying
\eqref{eq:packed-capacity} by $\widetilde O(N)$ proves the bound on
$T$.  A path meets at most $2D+3$ nodes, giving the bound on $h$.
All addresses and control masks depend only on the public circuit
and parameters.  Variable evaluation data are ordinary inputs.
Wire fan-out is unrestricted.  One common input fixed to $1$
and its negation supply all constant bits.  Replacing each binary Boolean gate by a bounded
number of NAND gates preserves both bounds.  The compiler can assign
levels by a topological traversal, find the splitting ancestor of
each occurrence in $O(\log(D+2))$ steps, sort the occurrences into
bundles and program the permutation networks within the stated time.
Generating the Boolean gates and computing the public transforms
and masks have the same soft cost as evaluating them.  Prime and
root search account for the additional polynomial term.

Use one input packet per input bit, one fixed packet of key-change
pairs per internal arithmetic stage and one fixed packet of
encrypted key planes per routing bundle.  Each fixed packet contains
$O(L)$ ciphertext pairs, hence $O(NL^2)$ bits.  There are
$\widetilde O(D+1)$ stages and bundles altogether.  This proves the
bounds on $J$ and the total packet length.  Omit unused keys.
In a first batch, generate all independent keys in parallel as
protected records.  Each key is incident to an input packet or a
transition, or is the final key.  In a second batch, generate the
two options at each input and all transition packets in parallel.
Each call needs at most two key records, fresh coins and a public
description of its operation of size $\poly(\lambda)$.  The
permutation masks are local to the public computation.  At the
output leaf all arrays have a common final key.  Each port uses one
ciphertext pair and the same fixed decryption circuit for slot zero.

Finally, order the keys by node visit and then by stage within each
node.  A secret occurs as an encrypted message, a squared key or an
automorphic image only under a strictly later key.  Replace the
ciphertext pairs under each key by independent uniform pairs, in
\emph{reverse} order.  At a replacement, all uses of the challenged
secret as a message under later keys have already disappeared.
Every shift $\mu$ under the challenged key is known from earlier
keys or the prescribed choices.  Given Ring-LWE samples
$(a,as+e)$, output $(as+e+\mu,-a)$ for these pairs.  This gives
their joint real distribution, while uniform samples give
independent uniform pairs.  One polynomial-sample challenge handles
all pairs for that key, including those reused across many arrays.
The final distribution is independent of the choices.  Applying the
same hybrids to the all-zero selection proves the claim, including
any deterministic public computation of the packets.  This argument
applies after simulating the private decoders, when neither the
final key nor the unselected ciphertexts are in the visible data.
\end{proof}
\section{Combining the bounds}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the packet sampler of Theorem~\ref{thm:packed}. Include its fixed
one as an extra packet, and read each final ciphertext as $2NL$ output
occurrences. Its reverse-order privacy proof works for a selection
made with arbitrary efficiently generated auxiliary information
independent of the packet sampler's random tape. Thus the sampler meets
the requirements of Proposition~\ref{prop:lift}. Its initial key records
are generated in the first batch. Its transition and input calls can
create the associated labels in the same computation that creates the
packet.

Since $N<2\lambda$,
\[
 \begin{aligned}
 S&=1+h+J+I+O=\soft(D+M+1),\\
 \soft(T\lambda)&=\soft(G\lambda)+
                   \soft\bigl(\lambda^2(D+M+1)\bigr).
 \end{aligned}
\]
The second summand, compiler cost, delivery cost and all short
computations fit in $(D+M+1)P(\lambda,n)$ for a fixed polynomial $P$.
The term depending on $G$ for each garbler consists of compiling the
public computation and constructing the public matrices. Neither
operation uses an input choice. The one-selection simulation and the
output guarantees are those of Proposition~\ref{prop:lift}.
\end{proof}

The absence of a separate per-gate communication charge matters for
very wide circuits. There are substantial costs even in a single
level of a descent. For example, the $m$ matrices $U_j$ and $m^2$
columns $C_{ji}$ in~\eqref{eq:read} contain $6L^3$ ring elements,
or $6NL^4$ bits, before any cost for protected computation.
Reducing these costs while preserving the short public matrices
would be necessary for a practical implementation.

\appendix
\section{Scope of formal verification}

The \href{https://github.com/guyz/papers/tree/main/2026/mpc/depth-succinct-garbling/Lean}{Lean files}
use Lean 4.36.0. They check the following steps. The first three
groups use the standard library, including integer division and
remainder laws and commutative ring normalization.

\para{Authentication}
In an arbitrary commutative ring, \code{Algebra.product} substitutes
the two exact labels, \code{Algebra.switch} assumes the old noisy
equation and \code{Algebra.linear} combines two pair equations.
\code{Algebra.read} checks a complete reader row over finite lists
given the parent equations, digit reconstruction and the selector
sum. \code{Algebra.reprogram} is the row identity in the Ring-LWE
reduction. \code{Algebra.refresh} checks the integer coefficient
formula given a positive step, a lifted difference up to a modulus
multiple and the low-residue inequalities that preclude crossing.

\para{Routing}
\code{Dyadic.route} and \code{Dyadic.sides} give the unique separating
height for $i<j<2^d$ and the left and right child positions.
\code{Dyadic.bundleCount} bounds a list of distinct valid time and
height pairs. \code{Dyadic.allBundles} bounds slots after padding
for any list and positive width. \code{Dyadic.twoLegs} assumes a
bundle count bound separately on each leg and the same number of
occurrences on both. Its additive term counts the two bounds
separately. The sharper joint count in the text uses the direction
assigned to each leaf and ancestor pair.

\para{Packed operations}
\code{Packed.roundBound} and \code{Packed.decode} prove signed
rounding and recovery under the strict scaled error inequality.
\code{Packed.centerExact} and \code{Packed.bitPlane} check centered
recovery for a modulus greater than twice the summand count and a
signed sum of bit products. \code{Packed.digits} checks binary
reconstruction modulo $2^L$. In a commutative ring, with the scale
cleared, \code{Packed.scaledProduct}, \code{Packed.switchRow} and
\code{Packed.keySwitch} prove phase identities under the displayed
decompositions. \code{Packed.digitError}, \code{Packed.switchError}
and \code{Packed.productError} give error estimates with explicit
size hypotheses and an abstract \code{Packed.CoeffNorm} satisfying
the sum, scalar and product bounds. The intended ring and norm
are justified in the text.

\para{Integrity}
The file \code{Protection.lean} uses Mathlib's characteristic-two
identities, finite sums and cardinalities, field laws and ring tactic.
\code{Protection.discrepancy}, \code{Protection.three\_roots} and
\code{Protection.badSalts\_card} give the residual polynomial and at
most two exceptional salts per nonzero shift over a finite field
of characteristic two. The proof compares adaptive checks to an
execution rejecting changes. The reply and comparison lemmas are
\code{Protection.answer\_eq} and \code{Protection.agreement}.
The proof counts exceptions in
\code{Protection.exclusions\_card} and the first discrepancy in
\code{Protection.first\_accepted\_change}. Given a finite sample
set, a fixed response strategy and uniform marginal salts,
\code{Protection.adaptive\_count} bounds the number of samples with
an accepted change by $2Q_0$ times the sample count divided by the
field size, in cross-multiplied form. Applying this abstraction to
the protocol requires the conditional independence argument of
Lemma~\ref{lem:protect}.

The formalization does not include the cryptographic hybrids, secure
computation backend, circuit compiler, Fourier transforms, full error
recurrences or asymptotic costs. The accompanying small examples
exercise arithmetic, reuse of hints and routing.

\end{document}